\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{microtype,xcolor,booktabs,fancyhdr}
\definecolor{ink}{HTML}{193B54}
\definecolor{link}{HTML}{125C78}
\usepackage[colorlinks,linkcolor=link,urlcolor=link,citecolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Unbounded degree of regularity for equations in 24 variables},
 pdfauthor={Ryan Alweiss (submitting contributor)}, pdfcreator={Codex (GPT-6.3 Astra Persistent) with LaTeX},
 pdfsubject={A counterexample to Rado's boundedness conjecture. 100\% AI-generated preprint.},
 pdfkeywords={partition regularity, degree of regularity, Ramsey theory, Fourier analysis, Alexander duality}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F_2}
\newcommand{\U}{\mathcal U}
\newcommand{\D}{\mathcal D}
\newcommand{\sT}{\mathbb T_*}
\newcommand{\sK}{\widetilde K}
\newcommand{\sL}{\widetilde L}
\newcommand{\wh}{\widehat}
\newcommand{\inte}{\operatorname{int}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tor}{\operatorname{tor}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\indi}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\DeclareMathOperator{\dist}{dist}
\newcommand{\sect}[1]{Section~\ref{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink} Unbounded degree of regularity\\[4pt] for equations in 24 variables\par}
  \vspace{9pt}
  {\normalsize Ryan Alweiss \textit{(submitting contributor)}\par}
  \vspace{4pt}
  {\small\color{ink} 100\% AI-generated by Codex (GPT-6.3 Astra Persistent) \quad\textperiodcentered\quad Preprint \quad\textperiodcentered\quad 12 December 2026\par}
\end{center}

\begin{abstract}
Rado's boundedness conjecture asks whether the number of colors needed to avoid monochromatic solutions of a non-partition-regular linear system can be bounded in terms of its dimensions. We give a negative answer for a single homogeneous equation. We construct a sequence of integer coefficient vectors in \(\Z^{24}\), each with no nonempty zero subsum, such that for every fixed \(r\) all sufficiently late equations have a monochromatic solution in every \(r\)-coloring of the positive integers. The solutions can be required to have pairwise distinct entries. The proof uses a Fourier count with growing coefficients to obtain a closed cover of a compact abelian group. Two automorphisms of an auxiliary group then allow a telescoping argument. Local cohomology supplies the interior points needed to return from the cover to the count.
\end{abstract}

\section{Introduction}\label{sec:intro}

In 1916 Schur~\cite{Schur} found a coloring argument for a question about powers modulo a prime. In every finite coloring of the positive integers there are \(x,y,z\) of one color with \(x+y=z\). Fix \(m\) and color the nonzero residues modulo a sufficiently large prime according to the cosets of the subgroup of \(m\)-th powers. There are at most \(m\) colors. Schur's finite theorem gives such a triple with \(z<p\). Dividing by \(z\) shows that \(1\) is the sum of two nonzero \(m\)-th powers modulo that prime.

Rado's 1933 dissertation~\cite{Rado} put Schur's theorem into a general theory of systems of linear equations. A system is \emph{\(r\)-regular} if every \(r\)-coloring of \(\N=\{1,2,\ldots\}\) admits a solution whose entries all have the same color. It is \emph{partition regular} if this holds for every finite \(r\). Equal entries are allowed. Rado's columns condition characterizes the partition-regular homogeneous systems. For one equation
\begin{equation}\label{eq:basic}
                  a_1x_1+\cdots+a_nx_n=0,\qquad a_i\in\Z\setminus\{0\},
\end{equation}
the criterion is particularly simple. The equation is partition regular if and only if there is a nonempty set \(I\subseteq\{1,\ldots,n\}\) with \(\sum_{i\in I}a_i=0\).

Suppose there is no such set. Write \(c(a)\) for the least number of colors in a coloring with no monochromatic solution of \eqref{eq:basic}. The \emph{degree of regularity} is \(c(a)-1\). The necessity argument in Rado's theorem~\cite{Rado} gives a concrete coloring, described also in~\cite[\S1]{HLS}. Take a prime \(p>\sum_i|a_i|\), and color \(x\) by its first nonzero base-\(p\) digit, starting at the units place. In a monochromatic solution, divide by \(p^{\min_i v_p(x_i)}\) and reduce modulo \(p\). The coefficients at the minimum valuation would sum to zero modulo \(p\), which is impossible.

The prime needed for this coloring can be arbitrarily large, even in three variables. Consider
\[
                            x+y=(m!+1)z,\qquad m\ge2 .
\]
For every prime \(p\le m\), the solution \((m!+1-p,p,1)\) has all three first nonzero digits equal to \(1\). Could a different coloring keep the number of colors bounded uniformly?

\newpage
\subsection{The boundedness problem}

Rado's boundedness conjecture asks whether, for each \(s,n\), there is a \(k(s,n)\) such that every \(k(s,n)\)-regular system of \(s\) linear equations in \(n\) variables is partition regular~\cite{FK,Rado}. Rado reduced the problem to one equation~\cite[\S1]{FK}. Fox and Kleitman~\cite[Theorem~1]{FK} used a result of Straus~\cite{Straus} to reduce it further to one homogeneous equation. In the notation above the question becomes
\[
              \text{For fixed \(n\), is \(\sup_a c(a)<\infty\)?}
\]
The supremum is over the vectors in \eqref{eq:basic} having no nonempty zero subsum. This is also Problem~21 in Green's collection~\cite{Green}.

The domain matters. In 1994 Bergelson, Deuber, Hindman and Lefmann~\cite{BDHL} gave a commutative ring over which the analogous bound fails for three variables, as discussed in~\cite[\S6.1]{FK}. For positive integers there are uniform bounds in two and three variables. In two variables it suffices to avoid a given positive ratio \(x/y\ne1\). Choose a prime at which the ratio has nonzero valuation \(h\) and color \(x\) by the parity of \(\lfloor v_p(x)/|h|\rfloor\). The entries of any solution have opposite colors. In 2003 Hindman, Leader and Strauss~\cite[\S1, Question~2]{HLS} emphasized that even the three-variable case was open. Fox and Kleitman~\cite[Theorem~2]{FK} proved in 2006 that \(c(a)\le24\) for three variables. Recent preprints~\cite{Smaran,Tanaka} and a formalization~\cite{Wiseman} report the improvement \(c(a)\le12\).

A second question attributed to Rado~\cite[Conjecture~5]{AFG} asks which finite degrees can occur when the number of variables may grow. Alexeev and Tsimerman~\cite{AT} realized every positive degree. Fox and Radoi\v ci\'c proposed a particularly simple family, as recorded by Alexeev, Fox and Graham~\cite[\S1]{AFG}. Golowich~\cite[Theorem~1.1]{Golowich} proved that for \(n\ge2\) the equation
\[
                   x_1+2x_2+\cdots+2^{n-2}x_{n-1}=2^{n-1}x_n ,
\]
has degree exactly \(n-1\). The upper bound uses the valuation coloring of Fox and Radoi\v ci\'c~\cite[\S1]{AFG}. If all \(v_2(x_i)\) agree modulo \(n\), the valuations of the \(n\) terms are distinct modulo \(n\), so the term of least valuation cannot cancel. In these examples the number of variables grows with the degree. Our construction keeps it fixed.

\begin{thm}\label{thm:main}
There exist vectors \(a^{(k)}\in(\Z\setminus\{0\})^{24}\) and integers \(N_k\to\infty\) with the following properties.
\begin{enumerate}
\item No nonempty subsum of the entries of any \(a^{(k)}\) is zero.
\item For every \(r\ge1\), all sufficiently large \(k\) have the property that every \(r\)-coloring of \([N_k]=\{1,\ldots,N_k\}\) admits a monochromatic solution of
\[
                      \sum_{i=1}^{24}a_i^{(k)}x_i=0
\]
with pairwise distinct entries.
\end{enumerate}
\end{thm}

For a fixed equation with at least three nonzero coefficients, qualitative
pairwise distinctness also follows from Gandhi, Golowich and Lov\'asz's
strong regularity theorem~\cite[Theorem~2.2]{GGL}, by imposing
\(x_i-x_j\ne0\) for all \(i<j\). None of these forms is proportional to
our equation. That theorem does not supply the uniform positive-fraction
estimate in Section~7.

Thus \(c(a^{(k)})\to\infty\), disproving the boundedness conjecture already for one equation. In fact, at least a positive fraction of all solutions in the box are monochromatic with distinct entries. The fraction depends only on \(r\), as we show in \sect{sec:countend}.

\subsection{How the construction works}

In our sequence the sum of the first four coefficients is eventually divisible by every fixed positive integer. The first-digit argument then allows these four terms to cancel modulo any fixed prime. How can we force an exact solution in some class of every coloring? We let the interval and the coefficients grow together and keep track of two scales.

We start with twenty coefficients chosen for a cancellation identity. We split some of them to create three coprime pairs, at a cost of four extra variables. Each pair gives a uniform bound on a Fourier integral. Two pairs control the full integral, and having three means we can still use two after removing any one factor. As a result, the normalized count of solutions is determined to any prescribed accuracy by boundedly many short frequency intervals.

If the normalized monochromatic count tended to zero, we would obtain a finite closed cover of a compact connected abelian group. We use the part of the cover corresponding to integers of size \(o(N_k)\). There the real coordinate in the limiting equation vanishes, and the twenty original coefficients reappear as homomorphisms. The Fourier count rules out a configuration in one member of the cover provided one designated point lies in its interior. A convolution density may vanish at a point of its support. The interior point gives us room to correct the equation after moving to a place where the density is positive.

To produce the configuration, we lift the group to a product with two shifts. The simplest identity behind the construction is
\[
       \sum_{j=0}^{m-1} R^j u_j -
          R\sum_{j=0}^{m-1} R^j u_{j+1}=u_0-R^m u_m .
\]
Only the endpoints survive. The two lists of indices form an edge of the shift graph~\cite[Definition~42]{Hajnal}. We use Ramsey's theorem on two sets of indices to make all four choices of lists monochromatic. The extra terms in the original list of twenty will cancel the endpoints. The coefficients are chosen so that the two shift constructions together retain every frequency needed for the equation.

The main topological difficulty is to arrange interior for the sums while the endpoints obey several simultaneous closed conditions. We use the smallest degree in which local relative cohomology detects a closed set. If adding many summands does not lower this degree, a local cohomology class acquires translation symmetries. The shifts force those symmetries to generate a dense subgroup, and a reordering argument turns the local symmetries into interior.

\sect{sec:coeff} constructs the coefficients. \sect{sec:reduce} reduces the proof to a Fourier transfer lemma and a lemma on closed covers. \sect{sec:fourier} proves the former. Sections~\ref{sec:real} and~\ref{sec:cover} give the topological argument and prove the latter.

\paragraph{Authorship and review.}
The proof and text are 100\% AI-generated by Codex (GPT-6.3 Astra Persistent). Ryan Alweiss supplied the problem and is the submitting contributor. The first proof preceded the literature review. Below we cite the results used and also point out related arguments found during that review. As of this version, no part of the proof has been both checked and understood by a human.\looseness=-1\relax

\section{Choice of the coefficients}\label{sec:coeff}

\subsection{Two ratios}
Fix a transcendental \(\lambda\) with \(0<\lambda<1\). Our sequence is indexed by integers \(k\to\infty\). We suppress the index and write \(N=N_k\), \(a_i=a_i^{(k)}\). Set \(T=k!\). We choose positive integers \(C,D\), depending on \(k\), such that \(C\to\infty\), \(D/C\to\lambda\), and for every two fixed nonzero homogeneous polynomials \(P,Q\in\Z[X,Y]\),
\begin{equation}\label{eq:gcd}
             \gcd\big(P(T,T-1),Q(D,D-C)\big)=O_{P,Q}(1).
\end{equation}
We may discard finitely many initial indices throughout.

Here are details of the choice. Enumerate the nonzero homogeneous integer polynomials as \(Q_1,Q_2,\ldots\), including nonzero constants. Each \(Q_j(X,X-1)\) is a nonzero polynomial by homogeneity. For each prime \(p\) choose \(m(p)\ge 0\), with \(m(p)\to\infty\) as \(p\to\infty\), so that the first \(m(p)\) of these one-variable polynomials are nonzero modulo \(p\) and the sum of their degrees is less than \(p\). This is possible since each fixed initial segment qualifies for all sufficiently large primes. Choose a \(p\)-adic integer \(\tau_p\in\Z_p\) transcendental over \(\Q\) with residue avoiding all their roots. The degree bound gives such a residue, and each residue class in \(\Z_p\) is uncountable.

For all primes \(p\le T^k\) impose the congruences
\[
                 C\equiv 1,\qquad D\equiv\tau_p\pmod {p^k}.
\]
Let \(B\) be the product of these moduli. By the Chinese remainder theorem we can take \(C\ge kB\) and then choose \(D\) with \(|D-\lambda C|\le B\). This gives the stated limit. For fixed \(P,Q\), both values in \eqref{eq:gcd} are eventually nonzero. In fact
\begin{equation}\label{eq:height}
  |Q(D,D-C)|\asymp_Q C^{\deg Q},
\end{equation}
since \(Q(\lambda,\lambda-1)\ne0\). Also \(|P(T,T-1)|\le T^k\) eventually. Every prime dividing this last integer is therefore among the primes used in the congruences. All sufficiently large primes are excluded from the gcd by the residue condition for \(Q\). For each remaining prime, the valuation of \(Q(D,D-C)\) eventually equals that of \(Q(\tau_p,\tau_p-1)\), which is finite. This proves \eqref{eq:gcd}.

\subsection{Twenty coefficients and three replacements}
Set
\[
                A_1=CT,\qquad A_2=D,\qquad b_0=C-A_1-A_2.
\]
Start with the list of twenty entries
\begin{equation}\label{eq:twenty}
  b_0,\quad A_1,\quad A_2,\quad C,\quad
  \underbrace{A_1,\ldots,A_1}_{8},\quad
  \underbrace{A_2,\ldots,A_2}_{8}.
\end{equation}
We distinguish the first three entries from the other seventeen. Only \(b_0\) is negative. In a subsum containing \(b_0\), the presence of even one \(A_1\) makes the sum positive, since \(C>D\). Without \(A_1\) the sum is at most \(b_0+C+9D=2C-CT+8D<0\) once \(T\ge10\). Thus there is no nonempty zero subsum.

Let \(H\) be an integer exceeding twice the sum of the absolute values in \eqref{eq:twenty}. Split the distinguished \(A_1\) into \(H,A_1-H\) and put
\[
                 c_1=H,\qquad c_2=A_1-H,\qquad c_3=b_0.
\]
There is still no nonempty zero subsum. A subsum using exactly one part equals \(\pm H+s\), where \(s\) is a subsum of the original list and \(|s|<H/2\). Choose \(M\) a positive multiple of \(|c_1 c_2 c_3|\) with \(M>100 k H\), and set \(N=M^k\). Replace each \(c_j\) by the pair
\begin{equation}\label{eq:raw}
       a_{2j-1}=2^{j-1}M+1,\qquad a_{2j}=c_j-2^{j-1}M-1
       \qquad(1\le j\le 3).
\end{equation}
As \(a_7,\ldots,a_{24}\) take, in order, the last eighteen entries of \eqref{eq:twenty}, starting with the distinguished \(A_2\).

Each pair in \eqref{eq:raw} is coprime since its first member is \(1\) modulo \(|c_j|\). A subsum which takes just one member of at least one pair has coefficient
\(\eps_1+2\eps_2+4\eps_3\) on \(M\), with \(\eps_j\in\{-1,0,1\}\) not all zero. The coefficient is nonzero and the rest is \(O(H)=o(M)\). Taking only complete pairs reduces to the previous list. This proves the zero-subsum assertion for the final list. We will prove \(r\)-regularity on \([N]=\{1,\ldots,N\}\) for every fixed \(r\) and all sufficiently large \(k\).

The first four entries of the final list sum to \(A_1=o(M)\), divisible eventually by every fixed positive integer. Entries 5 and 6 sum to \(b_0\). The three coprime pairs have absolute values comparable to \(M\). All other entries are \(o(M)\).

\paragraph{Why these replacements are useful.}
We will test the first four variables at one common value and the next two at another. This recovers the twenty entries in \eqref{eq:twenty}. In the Fourier argument each coprime pair provides an independent bound on the integral in \eqref{eq:pair}. Two such pairs suffice to count solutions, and having three leaves two available even after we remove any one factor from the integrand.
\section{Reduction to two lemmas}\label{sec:reduce}

For an \(r\)-coloring \(\chi\) of \([N]\), let \(Z_k(\chi)\) count its ordered monochromatic solutions to \(\sum_{i=1}^{24}a_i x_i=0\), including those with repeated entries. We first show that \(M Z_k(\chi)/N^{23}\) is bounded below by a positive constant depending only on \(r\), uniformly in \(\chi\) for all sufficiently large \(k\). We will remove the solutions with repeated entries in \sect{sec:countend}.

If the bound fails, fix \(r\) witnessing failure. We can choose a subsequence of indices and colorings \(\chi_k\) along it such that
\begin{equation*}\tag{*}\label{eq:small}
                   \frac{M}{N^{23}}Z_k(\chi_k)\longrightarrow0 .
\end{equation*}
Work on this subsequence. Two lemmas will convert these colorings into a closed cover of a compact group and then force a forbidden configuration in that cover.

\subsection{Groups of frequencies}
Write \(\T=\R/\Z\), with distance to zero denoted by \(\|\cdot\|_{\T}\). Fix a nonprincipal ultrafilter \(\U\) on the subsequence. Let \(\sT\) be the group of sequences in \(\T\) modulo equality on a set in \(\U\). All limits, \(O\) and \(o\) for sequences in this argument are along \(\U\). For instance \(z=O(w)\), for \(w>0\), means \(|z|\le C_0 w\) on a set in \(\U\) for a fixed constant \(C_0\). An integer sequence acts by termwise multiplication on \(\sT\). For a positive scale \(P\) tending to infinity put
\[
  \D_P=\{\theta\in\sT:\|\theta\|_{\T}=O(1/P)\},
  \qquad
  \Gamma^\infty=\sT/\D_N,\qquad \Omega^\infty=\sT/\D_{MN}.
\]
The groups \(\Gamma^\infty,\Omega^\infty\) are divisible. Their torsion subgroups are the constant rational points \(\Q/\Z\). Indeed, if \(q\theta\in\D_P\) for a fixed positive integer \(q\), then \(\theta\) is within \(O(1/P)\) of a \(q\)-torsion point. One of the finitely many choices works on a set in \(\U\). Multiplication by an integer sequence \(b=O(M)\) defines a homomorphism
\[
                 \mu_b:\Omega^\infty\longrightarrow\Gamma^\infty.
\]

We use countable divisible subgroups \(\Omega,\Gamma\) of these two groups containing their respective torsion subgroups, such that
\(\mu_{a_i}\Omega\subset\Gamma\) for all \(i\). Thus \(\mu_b\Omega\subset\Gamma\) for any fixed integer linear combination \(b\) of the \(a_i\), in particular for every entry of \eqref{eq:twenty}. Write
\[
     \Omega_0=\Omega/\tor\Omega,\qquad
     \Gamma_0=\Gamma/\tor\Gamma,\qquad
     L=\wh{\Omega_0},\qquad K=\wh{\Gamma_0}.
\]
Here a hat on a discrete group denotes its compact dual, the homomorphisms to \(\T\) with pointwise convergence. For these countable groups the compact duals are metrizable. The two torsion-free divisible groups are rational vector spaces. For the indicated \(b\), let \(B_b:K\to L\) be dual to the map on these vector spaces induced by \(\mu_b\). In particular \(B_{b+b'}=B_b+B_{b'}\). We use Pontryagin duality~\cite[Ch.~4]{Folland}, in particular the fact that the dual of an injection of discrete groups is surjective. A continuous surjective homomorphism of compact groups is open, since it is a quotient map.

\begin{lem}[Fourier transfer]\label{lem:fourier}
Under assumption~\eqref{eq:small} there exist such countable groups \(\Omega,\Gamma\) and a closed cover \(S_1,\ldots,S_r\) of \(K\) with the following property. Label the entries of \eqref{eq:twenty} by \(b_0,b_1,\ldots,b_{19}\), so \(b_1=A_1,\ b_2=A_2,\ b_3=C\). For no \(c\) is there a solution
\begin{equation}\label{eq:forbidden}
     \sum_{i=0}^{19} B_{b_i}x_i=0,\qquad
     x_i\in S_c\ \ (0\le i\le19),\qquad
     x_0\in\inte_K S_c .
\end{equation}
\end{lem}

The proof is in \sect{sec:fourier}. We need room to vary the two variables associated with \(b_0\) independently. The next lemma puts all four choices of the shifted sums in the interior of a single cover member.

\subsection{A closed-cover lemma}
Let \(F_1,F_2\) be countable rational vector spaces and \(U_g:F_g\to F_g\) linear automorphisms, \(g=1,2\), satisfying
\begin{equation}\label{eq:free}
          f(U_g)\ \text{is injective for every nonzero } f\in\Q[z].
\end{equation}
Put \(X_g=\wh{F_g}\), \(X=X_1\times X_2\), \(R_g=\wh{U_g}\) and \(R=R_1\times R_2\). By a sign change of a point of \(X\) we mean a choice of \(+\) or \(-\) on each of its two coordinates, independently. We write \((x)_g\) for the \(g\)-th coordinate.

\begin{lem}[Two shifts and a closed cover]\label{lem:cover}
Let \(E_1,\ldots,E_r\) be a closed cover of \(X\). There are a color \(c\), an integer \(m\ge1\) and points
\[
           p,\ h_*,\ h_{g,i}\in X\qquad(g=1,2,\ 0\le i\le m)
\]
such that every sign change of each of
\[
           p,\quad h_*,\quad R^m h_*,\quad h_{g,i},\quad R^m h_{g,i}
\]
belongs to \(E_c\). Moreover, putting
\[
             y_g^s=\sum_{j=0}^{m-1}R_g^j(h_{g,j+s}-h_*)_g
               \qquad(s=0,1),
\]
we have
\begin{equation}\label{eq:window}
        p+2(y_1^{s_1},y_2^{s_2})\ \in\ \inte_X E_c
           \qquad(s_1,s_2\in\{0,1\}).
\end{equation}
\end{lem}

The proof occupies Sections~\ref{sec:real} and~\ref{sec:cover}. The sign choices let us realize a prescribed value in one coordinate while canceling the other. For example \((u,v)+(u,-v)=2(u,0)\).

\subsection{Constructing the two shifts}\label{sec:ratios}
We now produce a continuous surjective homomorphism
\begin{equation}\label{eq:phitarget}
    \ph:X_1\times X_2\longrightarrow K,\qquad
    \ph(z_1,z_2)=\ph_1(z_1)+\ph_2(z_2),
\end{equation}
with shifts as in Lemma~\ref{lem:cover} satisfying
\begin{equation}\label{eq:intertwine}
          B_{A_g}\ph_g R_g=B_{A_g-C}\ph_g\qquad (g=1,2).
\end{equation}
The idea is to discard, for each ratio separately, the frequencies on which it satisfies a polynomial relation at the relevant scale. The gcd condition \eqref{eq:gcd} ensures that the two quotients together still detect every frequency modulo torsion.

For the moment fix one of the two pairs
\[
             (a,b)=(T,T-1)\quad\text{or}\quad (a,b)=(D,D-C),
             \qquad l=\max(|a|,|b|).
\]
For each integer \(j\ge0\) let \(W_j\) consist of those \(\theta\in\sT\) for which
\begin{equation}\label{eq:W}
         \|P(a,b)\theta\|_{\T}=O(l^{j+\deg P}/N)
\end{equation}
for some fixed, nonzero, homogeneous \(P\in\Z[X,Y]\). All such \(P(a,b)\) are eventually nonzero. The sets \(W_j\) are subgroups since multiplying the witnessing polynomials for two elements gives a common witness. They contain \(\D_N+\Q/\Z\). Each \(G_j=\sT/W_j\) is a rational vector space, by divisibility and because any fixed integer multiplier can be absorbed into \(P\).

If \(J\) is a nonzero homogeneous integer polynomial of degree \(s\), then
\[
                  J(a,b)\theta\in W_{j+s}\quad\Longleftrightarrow\quad
                  \theta\in W_j .
\]
The reverse implication uses \(|J(a,b)|=O(l^s)\). For the forward implication multiply a witnessing polynomial by \(J\). Multiplication by \(J(a,b)\) on \(\sT\) is surjective, so it gives an isomorphism \(G_j\to G_{j+s}\). In particular multiplication by \(a,b\) gives two isomorphisms \(G_0\to G_1\). Define \(U=a^{-1}b\) on \(G_0\) using these isomorphisms. Every nonzero \(f\in\Q[z]\) acts invertibly by \(f(U)\). Indeed after clearing denominators and multiplying into \(G_{\deg f}\) by \(a^{\deg f}\), the map is multiplication by the homogenization of \(f\), since the multiplication maps at all the levels commute.

Use superscripts \(1,2\) for the two choices of \((a,b)\). We claim
\begin{equation}\label{eq:wintersection}
                W_0^1\cap W_0^2=\D_N+\Q/\Z.
\end{equation}
For a common element, the first condition puts its representative within \(O(T^{\deg P}/N)\) of a rational point of denominator dividing \(|P(T,T-1)|\). The second puts it within \(O(1/N)\) of a rational point of denominator dividing \(|Q(D,D-C)|\), using \eqref{eq:height}. Both denominators and \(T^{\deg P}\) are bounded by fixed powers of \(M\). Since \(N=M^k\), the two rational points must coincide on a set in \(\U\), by the lower bound on the distance between distinct rational points. Their common denominator is bounded by \eqref{eq:gcd}. Thus one fixed rational point works on a set in \(\U\), proving the claim.

By \eqref{eq:wintersection}, the restrictions \(q_g:\Gamma_0\to G_0^g\) of the two quotient maps are jointly injective. Here \(\Gamma_0\) is naturally a subgroup of \(\sT/(\D_N+\Q/\Z)\). Take \(F_g\subset G_0^g\) to be the rational span of all integer iterates of \(q_g\Gamma_0\) under the corresponding \(U\), with positive and negative iterates included. This is countable. Set \(U_g=U|_{F_g}\). The duals of \(q_g:\Gamma_0\to F_g\) give \(\ph_g\) as in \eqref{eq:phitarget}. Finally, in the corresponding pair we have the integer identity
\[
                         b A_g=a(A_g-C).
\]
Applying it to representatives of elements of \(\Omega_0\) gives
\(U_g q_g\mu_{A_g}=q_g\mu_{A_g-C}\) on the torsion-free quotients. Dualizing gives \eqref{eq:intertwine}.

\subsection{How the terms cancel}
Apply Lemma~\ref{lem:cover} to \(E_c=\ph^{-1}(S_c)\). The table gives the inputs to \(\ph\) for the first four entries of \eqref{eq:twenty}. In particular, the input for \(b_0\) lies in \(\inte_X E_c\) by \eqref{eq:window}. Its image \(x_0\) lies in \(\inte_K S_c\) since \(\ph\) is open.
\[
\begin{array}{c@{\qquad}l}
 \toprule
 \text{Entry}&\text{Input to }\ph\\
 \midrule
 b_0 & p+2(y_1^1,y_2^1)\\
 A_1 & p+2(y_1^0,y_2^1)\\
 A_2 & p+2(y_1^1,y_2^0)\\
 C   & -p \\
 \bottomrule
\end{array}
\]
The contributions of \(p\) cancel. In coordinate \(g\), the coefficients on \(y_g^0\) and \(y_g^1\) are \(A_g\) and \(C-A_g\), respectively, apart from the factor 2. Thus \eqref{eq:intertwine} gives the remainder
\[
    2\sum_{g=1}^2
          B_{A_g}\ph_g(y_g^0-R_g y_g^1).
\]
For each \(g\) the difference telescopes to
\[
         (h_{g,0})_g-(h_*)_g-(R^m h_{g,m})_g+(R^m h_*)_g.
\]
For a term \(\eps(z)_g\) in this expression, use two of the eight remaining entries \(A_g\). Assign them the \(\ph\)-images of the two sign changes of \(z\) with sign \(-\eps\) in coordinate \(g\) and opposite signs in the other coordinate. They lie in \(S_c\) and cancel exactly the contribution of this term. The four terms use all eight entries. This produces \eqref{eq:forbidden}, a contradiction. It remains to prove the two lemmas.
\section{Fourier transfer}\label{sec:fourier}

We first place the counting argument in context. Croot~\cite{Croot} compared counts of three-term progressions for different prime moduli. Building on that method, Candela and Sisask~\cite[Corollary~3.8]{CS} transferred functions between large cyclic groups of prime order and the circle while approximately preserving solution counts for admissible linear forms of bounded multiplier height. Szegedy~\cite[Theorem~4 and \S\S5--7]{Szegedy} used Fourier limits and ultraproducts to study counts of fixed linear configurations of true complexity at most one.

Here the equation changes with the interval. A frequency in the counting integral must be resolved at scale \(1/(MN)\), while a frequency in a single color class only needs resolution \(1/N\). The three coprime pairs give a bound for the discarded part of the integral that is uniform as the coefficients grow. We give the transfer argument in full, including the passage from a density to its closed support.

We prove Lemma~\ref{lem:fourier}. We work with the six variables from \eqref{eq:raw} together with the eighteen singleton entries. All Haar measures on compact groups are normalized to have mass one, and the real line carries Lebesgue measure. We write \(\ee(t)=\exp(2\pi i t)\).

\subsection{Locating the Fourier mass}
For a fixed color, let \(f_N\) be its indicator on \([N]\) under \(\chi_k\), and write
\[
               F_N(\xi)=N^{-1}\sum_{x=1}^N f_N(x)\ee(x\xi).
\]
For each of the three pairs \((i,j)=(1,2),(3,4),(5,6)\) we have
\begin{equation}\label{eq:pair}
       MN\int_\T |F_N(a_i\theta)F_N(a_j\theta)|^2\,d\theta=O(1).
\end{equation}
Indeed, by orthogonality the integral is bounded by \(N^{-4}\) times the number of solutions to
\(a_i(x-x')+a_j(y-y')=0\) in \([N]^4\). The two differences are \((a_j v,-a_i v)\) with \(v\in\Z\), by coprimality, and there are \(O(1+N/M)\) choices of \(v\) and at most \(N^2\) choices per \(v\).

Cauchy--Schwarz on two pairs bounds \(MN\int_\T |\prod_i F_N(a_i\theta)|\,d\theta\) by a constant. Moreover, on the set where at least one factor has modulus less than \(\delta\), the integral of the absolute value multiplied by \(MN\) is \(O(\delta)\). For each possible small factor there remain two disjoint pairs avoiding it, so the same estimate applies after extracting \(\delta\).

The set where all factors have modulus at least \(\delta>0\) can be covered by a bounded number (depending on \(\delta\)) of arcs of radius \(O_\delta(1/(MN))\). Around each such point both factors of the first pair have modulus at least \(\delta/2\) on an arc of radius \(c_0\delta/(MN)\), for a fixed \(c_0>0\), by differentiating the sums. Each such arc contributes at least \(2c_0\delta(\delta/2)^4\) to the left hand side of \eqref{eq:pair}, so a disjoint family has size \(O(\delta^{-5})\). Doubling the radii in a maximal disjoint family gives the cover.

For each color and \(\delta=1/j\), \(j\ge2\), choose these covers and take the sequences of their centers, padding with zeros to a common bound on the number of centers for that color and \(\delta\). Let \(\Omega\) be a countable divisible subgroup of \(\Omega^\infty\) containing the classes of all these sequences and all torsion. Choose \(\Gamma\subset\Gamma^\infty\) countable divisible containing all \(\mu_{a_i}\Omega\) and all torsion. These choices are possible by successively adjoining roots in the ambient divisible groups. This is the choice used in \sect{sec:reduce}.

\subsection{The limiting variables}
Use the full compact duals \(\sK=\wh\Gamma\), \(\sL=\wh\Omega\). Inside them \(K,L\) are the subgroups annihilating torsion. These are the respective identity components. Indeed their duals are torsion-free, so they are connected, and every character of finite order vanishes on the identity component. Write \(\widetilde B_i:\sK\to\sL\) for the dual of \(\mu_{a_i}:\Omega\to\Gamma\), so its restriction to \(K\) is \(B_{a_i}\).

For each designated pair \((i,j)\), the map \(\omega\mapsto(\mu_{a_i}\omega,\mu_{a_j}\omega)\) is injective. Represent a kernel element by \(\theta\) and take a real lift at each index. Let \(n_i,n_j\) be nearest integers to \(a_i\theta,a_j\theta\), respectively. Both errors are \(O(1/N)\). Thus the integer \(a_i n_j-a_j n_i\) is \(O(M/N)=o(1)\), so it vanishes on a set in \(\U\). Coprimality makes \(n_i/a_i=n_j/a_j\) an integer. Since \(|a_i|\asymp M\), this gives \(\theta\in\D_{MN}\). The map stays injective on quotienting by torsion, since if both images are torsion some fixed positive integer kills both. Hence
\begin{equation}\label{eq:paironto}
    \widetilde B_i\sK+\widetilde B_j\sK=\sL,\qquad
    B_{a_i} K+B_{a_j} K=L .
\end{equation}

To keep track of real frequencies, put
\(\mathcal D^{\circ}_P=\{\theta\in\sT:\|\theta\|_\T=o(1/P)\}\).
The exact sequence
\[
    0\longrightarrow\R\longrightarrow\sT/\mathcal D^{\circ}_P
          \longrightarrow\sT/\D_P\longrightarrow0
\]
has first map \(u\mapsto u/P\). Indeed \(\D_P/\mathcal D^{\circ}_P\) is identified with \(\R\) by taking the ultralimit after multiplication of the small real representative by \(P\). The sequence splits. For instance, quotient the middle divisible group by its torsion. The displayed \(\R\) embeds in the resulting rational vector space, so a rational linear retraction onto it gives a retraction of the original middle group.

Choose additive sections for \(P=N,MN\), and representatives \(\rho_\gamma,\sigma_\omega\in\sT\) of their values for \(\gamma\in\Gamma,\ \omega\in\Omega\), respectively. Additivity of the representatives is only asserted modulo the corresponding \(\mathcal D^{\circ}_P\). Thus for each \(i\) there is an additive map \(\beta_i:\Omega\to\R\) determined by
\begin{equation}\label{eq:beta}
       a_i\sigma_\omega=\rho_{\mu_{a_i}\omega}+
                    \beta_i(\omega)/N+o(1/N)\pmod1 .
\end{equation}
Put \(\alpha_i=\lim_\U a_i/M\). For the three pairs these numbers are nonzero, and the other \(\alpha_i\) are zero. Define
\[
   G=\R\times\sK,\qquad Y=\R\times\sL,\qquad
   P_i(t,x)=\big(\alpha_i t,\ \widetilde B_i x+\eta_i(t)\big),
   \qquad \eta_i(t)(\omega)=t\beta_i(\omega)\pmod1 .
\]
The \(P_i:G\to Y\) are continuous homomorphisms. In particular \(\eta_i(t)\in L\), since \(\beta_i\) vanishes on torsion. The real coordinate records the limit of \(x/N\), and the \(\eta_i\) record the possible incompatibility of the two chosen sections with multiplication by \(a_i\).

For each color \(c\) let \(f_N\) denote its indicator on \([N]\). There is a measurable \(f_c:G\to[0,1]\), zero off \(D_0=[0,1]\times\sK\), such that
\begin{equation}\label{eq:weak}
 \lim_{\U} N^{-1}\sum_{x=1}^N f_N(x)\psi(x/N)\ee(x\rho_\gamma)
     =\int_{D_0} f_c(t,z)\psi(t)\ee(z(\gamma))\,dt\,dz
\end{equation}
for every continuous \(\psi\) on \([0,1]\) and every \(\gamma\in\Gamma\). Also \(\sum_c f_c=1\) almost everywhere on \(D_0\).

To verify this, use the left hand side as a functional on finite sums of tests \(\psi(t)\ee(z(\gamma))\). The lattice realizations respect products and conjugation up to uniform \(o(1)\) errors because the section is additive modulo \(\mathcal D^{\circ}_N\). For the uncolored function \(1\) the limiting functional is integration on \(D_0\). This follows from Riemann sums at \(\gamma=0\), and for \(\gamma\ne0\) from geometric summation on intervals and \(N\|\rho_\gamma\|_\T\to_\U\infty\). For each color the functional \(\Lambda_c\) thus satisfies
\[
       |\Lambda_c(Q)|^2\le\int_{D_0}|Q|^2,\qquad
            0\le\Lambda_c(|Q|^2)\le\int_{D_0}|Q|^2
\]
for every test polynomial \(Q\), by Cauchy--Schwarz and \(0\le f_N\le1\). In particular it is well defined. The test algebra is uniformly dense in the continuous functions by Stone--Weierstrass. The \(L^2\) representation theorem gives \eqref{eq:weak}. Testing squared moduli and approximating indicators in \(L^4\) shows \(0\le f_c\le1\) almost everywhere, and summing gives the last assertion. We take Borel representatives with the stated bounds.

\subsection{Counting the solutions}
Fix \(c\), put \(f=f_c\), and let \(\nu_i=(P_i)_*(f\,dt\,dx)\) denote the pushforward measure on \(Y\). With the positive exponential convention for the Fourier transform, \eqref{eq:beta} and \eqref{eq:weak} give
\begin{equation}\label{eq:limits}
  \lim_{\U} F_N\big(a_i(\sigma_\omega+u/(MN))\big)
    =\int_G f(t,x)\ee\big((\beta_i(\omega)+\alpha_i u)t+x(\mu_{a_i}\omega)\big)\,dt\,dx
    =\wh\nu_i(u,\omega).
\end{equation}
The convergence is uniform for \(u\) in bounded intervals by the uniform Lipschitz bound in \(u\).

For every fixed finite \(\Lambda\subset\Omega\) and fixed \(B>0\), the arcs
\(\sigma_\omega+[-B,B]/(MN)\), \(\omega\in\Lambda\), are disjoint along \(\U\). The absolute integral bound following \eqref{eq:pair}, applied to these arcs, implies
\[
             \sum_{\omega\in\Omega}\int_\R
                     \left|\prod_{i=1}^{24}\wh\nu_i(u,\omega)\right|\,du
                     <\infty .
\]
Indeed first take the limit on a finite union by \eqref{eq:limits}, then take suprema over \(\Lambda,B\). For fixed \(\delta=1/j\), each chosen arc center for this color differs from its representative \(\sigma_\omega\) by \(O(1/(MN))\). There are only finitely many centers for this \(\delta\), so some fixed \(\Lambda,B\) cover all the chosen arcs on a set in \(\U\). The normalized absolute integral outside this union is \(O(\delta)\). The same bound holds for each fixed enlargement of \(\Lambda,B\), with the same implied constant.

Take the ultralimit for each such finite union separately. Its limiting integral differs from the ultralimit of the full normalized integral by \(O(\delta)\). By absolute convergence this estimate persists as the finite unions exhaust \(\R\times\Omega\) in the limiting variables. Letting \(\delta\) decrease to zero gives
\begin{equation}\label{eq:count}
    \lim_{\U} MN \int_\T \prod_{i=1}^{24} F_N(a_i\theta)\,d\theta
     =\sum_{\omega\in\Omega}\int_\R\prod_{i=1}^{24}\wh\nu_i(u,\omega)\,du .
\end{equation}
By orthogonality the expression inside the limit on the left is \(M/N^{23}\) times the number of solutions in color \(c\). It lies between zero and \(M Z_k(\chi_k)/N^{23}\), so \eqref{eq:small} makes this limit zero for every color.

For a designated pair \((i,j)\), the measure \(\nu_i*\nu_j\) has bounded compactly supported density. To see this, dominate both input densities by \(\indi_{D_0}\). At fixed real input coordinates, the compact output is Haar by \eqref{eq:paironto}. The real output has bounded density since it is a nonzero linear form of two independent uniform variables on \([0,1]\). The same argument works for input indicators of any bounded real interval times the full compact group.
Convolving two such pair densities gives a continuous density by \(L^2\) translation continuity. Thus \(\nu_1*\nu_2*\nu_3*\nu_4\) has a continuous compactly supported density \(g\), and the full convolution has such a density \(g_{\rm all}\).

The right hand side of \eqref{eq:count} is \(g_{\rm all}(0)\) by Fourier inversion~\cite[\S\S4.2--4.3]{Folland}. More explicitly, apply ordinary Fourier inversion on \(\R\) to
\[
        s\longmapsto\int_{\sL}g_{\rm all}(s,y)\ee(y(\omega))\,dy
\]
for each \(\omega\), using the integrable transform in \eqref{eq:count}. At \(s=0\) these compact Fourier coefficients are absolutely summable. Their series recovers the continuous function \(g_{\rm all}(0,\cdot)\) by uniqueness, and evaluation at zero gives the assertion. We have therefore proved
\begin{equation}\label{eq:gzero}
                             g_{\rm all}(0)=0.
\end{equation}

\subsection{Moving off the boundary}
Let \(S'_c=\supp(f_c\,dt\,dx)\subset D_0\). These closed sets cover \(D_0\), including the slice \(t=0\). For the current color define
\[
        T_0:G^4\to Y,\quad T_0(v_1,\ldots,v_4)=\sum_{i=1}^4 P_i v_i,
       \qquad \Delta v=(v,v,v,v).
\]
We claim that
\begin{equation}\label{eq:densepos}
          O_c=\{v\in G:g(T_0\Delta v)>0\}
         \quad\text{is open and meets every relatively open nonempty part of }S'_c .
\end{equation}
It suffices to prove positivity almost everywhere on \(\{f>0\}\). Otherwise take a positive-measure set \(E\subset\{f>0\}\) where the displayed density vanishes. We have \(|E|<\infty\) since \(E\subset D_0\). On \(G^4\) the function
\[
            A(h)=\int_E\prod_{i=1}^4 f(v+h_i)\,dv
\]
is continuous by \(L^1\) translation continuity and boundedness of \(f\). It is positive at zero. Thus \(A\ge\kappa>0\) on some relatively compact neighborhood \(U\) of zero.

The pushforward under \(T_0\) of Haar measure restricted to \(U\) dominates a positive multiple of Haar measure near \(0\in Y\). Indeed, take a smaller relatively compact open neighborhood \(V\) with \(V-V\subset U\). The pushforward of \(\indi_V\) has a nonzero bounded compactly supported density \(w\) by bounding \(\indi_V\) by the indicator of \(([-B,B]\times\sK)^4\) for large \(B\) and using the pair bounds above. Push forward
\[
             |V|\indi_U\ \ge\ \indi_V*\indi_{-V}.
\]
The right hand side gives the continuous density \(w*\check w\), where \(\check w(y)=w(-y)\), positive at zero. This proves the domination.

By Tonelli, \(\int_{G^4} A(h)\,dh=|E|\,\|f\|_1^4<\infty\). For every sufficiently small relatively compact open neighborhood \(W\) of zero in \(Y\), the change of variables \(v_i=v+h_i\) gives
\[
    \int_E\int_W g(T_0\Delta v+y)\,dy\,dv
        =\int_{T_0^{-1}W} A(h)\,dh\ \gg\ |W|.
\]
The lower bound uses \(A\ge\kappa\) on \(U\) and the preceding domination. The left hand side is \(o(|W|)\) as \(W\) shrinks to zero, by uniform continuity of \(g\) and its vanishing at \(T_0\Delta v\) on \(E\). This proves \eqref{eq:densepos}, since every neighborhood of any support point has positive \(f\)-mass.

By \eqref{eq:gzero} there cannot be \(v\in O_c\) and \(v_i\in S'_c\) for \(5\le i\le24\) with
\begin{equation}\label{eq:rawzero}
                       T_0\Delta v+\sum_{i=5}^{24} P_i v_i=0 .
\end{equation}
Otherwise the integral giving \(g_{\rm all}(0)\) by convolution would be positive, by continuity of \(g\) and the definition of support.

Finally set \(S_c=\{x\in K:(0,x)\in S'_c\}\). This is a closed cover of \(K\). If \eqref{eq:forbidden} held, put all raw variables belonging to entry \(b_i\) at \((0,x_i)\). Thus the first four equal \((0,x_1)\), the next two equal \((0,x_0)\), and the sum of their images together with the singleton images is zero. By \eqref{eq:densepos} move the first four together to a point \(v\in O_c\) arbitrarily close to \((0,x_1)\).

The change in the sum belongs to \(\{0\}\times L\). Indeed the four \(\alpha_i\) sum to zero and the \(\eta_i\) take values in \(L\). Also, for every fixed torsion element \(\omega\in\Omega\), we have \(\mu_{CT}\omega=0\) since \(T=k!\) is eventually divisible by its order. Thus \(\sum_{i=1}^4\widetilde B_i\) maps all of \(\sK\) into \(L\), even if the compact coordinate of \(v\) moves outside \(K\).

Take an open neighborhood \(U_0\) of \(x_0\) in \(K\) contained in \(S_c\). By \eqref{eq:paironto} the map \((x,y)\mapsto B_{a_5}x+B_{a_6}y\) from \(K^2\) onto \(L\) is open. Its image of \(U_0^2\) contains a neighborhood of \(B_{b_0}x_0\) in \(L\). For \(v\) sufficiently close to \((0,x_1)\), we can therefore cancel the change exactly by moving the fifth and sixth points within \(\{0\}\times U_0\). This gives \eqref{eq:rawzero}, a contradiction, and proves Lemma~\ref{lem:fourier}.
\newpage
\section{Interior of sums in a real vector space}\label{sec:real}

We prepare the topological argument for Lemma~\ref{lem:cover}. In this section \(V\) is a finite or countable product of real lines, with the product topology. We use singular homology and cohomology with coefficients in \(\F\). For the exact sequences, chain homotopies and products used below, see~\cite[Chs.~2--3]{Hatcher} and~\cite[Chs.~4--5]{Spanier}. The only use of \v Cech cohomology will be in classical Alexander duality for compact pairs in a finite-dimensional real space. Over the field \(\F\), a cohomology class is determined by its evaluations on finite singular cycles, by the universal coefficient theorem.

\subsection{Local classes and their supports}
We want a measure of how many further summands might be needed to give a set interior. The measure we use is the least degree of a nonzero local relative cohomology group. The key point will be that if adding several summands fails to lower this degree, translations from the summands must preserve a local support.

For \(A\) relatively closed in an open set \(U\subset V\), define
\[
   q_U(A)=\min\{j\ge0:H^j(W,W\setminus A)\ne0
                            \text{ for some open }W\subset U\},
\]
taking \(+\infty\) for the empty minimum. We write \(q(A)\) if \(U=V\). This number is zero exactly when \(A\) has nonempty interior, by local path connectedness. If \(B\subset A\) are relatively closed in \(U\), then
\begin{equation}\label{eq:inject}
 H^j(W,W\setminus B)\longrightarrow H^j(W,W\setminus A)
          \quad\text{is injective for }j\le q_U(A)
\end{equation}
on every open \(W\subset U\). The kernel comes from \(H^{j-1}(W\setminus B,W\setminus A)\) in the exact sequence of a triple, and this group is zero by the definition. In particular \(q_U(B)\ge q_U(A)\).

Suppose \(q=q_U(A)<\infty\) and \(0\ne\alpha\in H^q(W,W\setminus A)\). Define the support \(Z\) of this local class to consist of the points of \(W\) where \(\alpha\) restricts nontrivially to every open neighborhood in \(W\). Then \(Z\) is relatively closed in \(W\), is contained in \(A\) and is nonempty. In detail, on any open subset where \(\alpha\) vanishes locally it vanishes globally. The image of any finite relative cycle in that subset is compact, so finitely many open sets of vanishing cover it. The class vanishes on their union by the relative Mayer--Vietoris sequence and induction, since the groups in degree \(q-1\) with support in \(A\) on all open intersections are zero. This gives zero evaluation on every cycle.

It follows in particular that \(\alpha\) restricts to zero on \(W\setminus Z\). The triple exact sequence therefore lifts \(\alpha\) to \(H^q(W,W\setminus Z)\). This lift restricts nontrivially on every open subset of \(W\) meeting \(Z\). Together with \eqref{eq:inject}, this gives \(q_{W'}(Z\cap W')=q\) for every such open \(W'\).

\subsection{Directions available in a support}
A patch of \(Z\) means a nonempty relatively open subset \(P\) of \(Z\). Let
\[
   E(P)=\{\ell\in V^*:\ell\text{ is constant on each compact connected subset of }P\},
\]
where \(V^*\) denotes the continuous real linear dual. Its functionals use only finitely many coordinates.

\begin{lem}\label{lem:directions}
For every patch of the support just constructed, \(\dim_\R E(P)\le q\). Consequently we can choose a patch \(P\) on which \(E(P')=E(P)\) for every nonempty relatively open \(P'\subset P\).
\end{lem}

\begin{proof}
Suppose that \(\ell_1,\ldots,\ell_{q+1}\in E(P)\) are linearly independent. Choose an open rectangular cylinder \(W_1\subset W\) with \(\varnothing\ne W_1\cap Z\subset P\). By the lift just obtained there is a nonzero relative \(q\)-cycle class in \((W_1,W_1\setminus Z)\). Choose a finite cycle representing it.

Project the cycle to a finite-dimensional coordinate subspace \(Y_1\), setting all other coordinates to zero. Retain the coordinates defining \(W_1\) and the functionals \(\ell_i\). Also retain enough coordinates that the straight-line homotopy to this projection keeps the boundary of the cycle in \(W_1\setminus Z\). This is possible by covering the compact image of its boundary chain by finitely many basic open cylinders in \(W_1\setminus Z\). Here and below the boundary chain means the chain after cancellation of equal faces. The projected cycle still represents a nonzero class, by the singular prism homotopy.

Let \(n=\dim Y_1\), and take a closed \(n\)-dimensional box \(B\subset W_1\cap Y_1\) whose interior in \(Y_1\) contains the projected cycle. Write \(L_1=B\cap Z\), \(L_0=\partial B\cap Z\). Alexander duality for compact pairs~\cite[Thm.~6.2.17 and \S6.9]{Spanier} gives
\begin{equation}\label{eq:alexander}
  0\ne H_q(\inte B,\inte B\setminus Z)\ \cong\
                      \check H^{n-q}(L_1,L_0).
\end{equation}
Indeed, the relative cycle cannot bound in the smaller pair. For the isomorphism, take the one-point compactification \(S^n\) of \(Y_1\) and use the compact pair
\((L_1\cup B', B')\) with \(B'=S^n\setminus\inte B\). The complementary pair is precisely \((\inte B,\inte B\setminus Z)\). By excision for compact pairs the relative \v Cech cohomology of \((L_1\cup B',B')\) is that of \((L_1,L_0)\). The compact-pair theorem applies even if \(L_1\) and \(L_0\) fail to be locally contractible.

Every component of \(L_1\) is compact and connected in \(P\). Thus it lies in a fiber of the \(q+1\) independent functionals on \(Y_1\), of dimension \(n-q-1\). We spell out why this forces the right hand side of \eqref{eq:alexander} to vanish. Each component has covering dimension at most \(n-q-1\) by the Euclidean dimension bound~\cite[Chs.~IV--V]{HW}. Given a finite open cover of \(L_1\), its restriction to each component has a finite open refinement of multiplicity at most \(n-q\). One may take the open vertex stars of a sufficiently fine triangulation of the affine fiber, restricted to the component. Shrink the refinement to a closed cover of that component. Small open thickenings in \(L_1\) preserve subordination and multiplicity by compactness, since only finitely many intersections need to stay empty.

In a compact Hausdorff space a component is the intersection of its clopen (both closed and open) neighborhoods. Indeed if this intersection were disconnected, two disjoint open sets would separate its two compact pieces. By compactness a finite intersection of the clopen neighborhoods would lie in their union. Its part on the side containing the component would be a smaller clopen neighborhood excluding the other piece, a contradiction. Thus the union of the thickenings contains a clopen neighborhood of the component. Take a finite subcover by these clopen sets and refine it to disjoint clopen pieces. This gives the same multiplicity bound on all of \(L_1\). The nerves of these cofinal refinements have dimension at most \(n-q-1\), so the relative \v Cech group in \eqref{eq:alexander} is zero. This is a contradiction.

Finally choose a patch maximizing \(\dim E(P)\), which is possible by the bound. Restricting to a smaller patch can only enlarge the space, so it must remain unchanged.
\end{proof}

\subsection{Interior from many summands}
A related finite-dimensional theorem of Banakh, Jab\l o\'nska and Jab\l o\'nski~\cite[Theorem~4]{BJJ} says that if compact connected sets \(K_1,\ldots,K_n\subset\R^n\) all contain \(0\) and one can choose linearly independent \(e_i\in K_i\), then their sum has interior. Here the patches may be disconnected and the product \(V\) may be infinite-dimensional. We obtain interior for the closure of the sum, with the number of summands controlled by the local cohomology degrees. The proof uses connected subsets of each patch to obtain local translation symmetries.

\begin{lem}\label{lem:sums}
Fix integers \(Q\ge1\) and \(m\ge (Q+1)^2+1\). Let \(P_0,\ldots,P_{m-1}\) be patches as in Lemma~\ref{lem:directions}, each from a class of minimal local degree at most \(Q\). Assume each \(E(P_j)\) remains unchanged on nonempty relatively open subpatches. Suppose that for every block \(I\) of \(Q+1\) consecutive indices,
\[
                         \bigcap_{j\in I}E(P_j)=\{0\}.
\]
Then \(\overline{P_0+\cdots+P_{m-1}}\) has nonempty interior. The same conclusion holds if each \(P_j\) is first restricted to any nonempty relatively open subpatch.
\end{lem}

\begin{proof}
All the hypotheses persist upon such restriction. Put \(F_k=\overline{\sum_{j<k}P_j}\) for \(1\le k\le m\). Each \(F_{k+1}\) contains a translate of \(F_k\), so \(q(F_k)\) is nonincreasing. Also \(q(F_1)\le Q\), since there is an open chart where \(P_0\) is relatively closed and has the nonzero class. In this chart \(F_1\) agrees with \(P_0\). If \(F_m\) has empty interior, the values are between \(1\) and \(Q\). There are at most \(Q\) constant runs, so \(m>Q(Q+1)\) forces a run of at least \(Q+2\) terms. Hence there is a \(k\) such that
\[
           q(F_k)=q(F_{k+Q+1})=q'\ge1.
\]
Write \(A=F_k,\ G=F_{k+Q+1}\), and \(I=\{k,\ldots,k+Q\}\).

Take a nonzero local class \(\alpha\) of degree \(q'\) with support in \(A\) and a point \(a\) of its support \(Z\). Restrict its domain to a cylinder
\[
           U=\{x:\|\ell(x-a)\|<4\},
\]
where \(\ell\) projects to finitely many coordinates with suitable rescalings and the norm is the maximum norm. For each \(j\in I\) choose a relatively open subpatch \(Y_j\subset P_j\) of \(\ell\)-diameter less than \(1/2\), containing a point \(y_j\). We keep \(G\) unchanged.

\paragraph{Translation of the local class.}
For fixed \(j\in I\) let \(z=\sum_{i\in I\setminus\{j\}}y_i\). We have \(A+z+v\subset G\) for all \(v\in Y_j\). On the common cylinder
\[
           U'=z+y_j+\{x:\|\ell(x-a)\|<2\}
\]
translate \(\alpha\) by \(z+v\), then map it into \(H^{q'}(U',U'\setminus G)\). These images are equal for all \(v\) in any one compact connected subset \(C'\subset Y_j\). To see this, pair with any finite relative cycle for \((U',U'\setminus G)\). The pairing is obtained by evaluating \(\alpha\) on the cycle translated back by \(z+v\). For fixed \(v\) the translated chain has compact image in \(U\) and its boundary has compact image in \(U\setminus A\). A small change of \(v\) and straight-line interpolation preserve both conditions, so the prism formula gives the same pairing. It is locally constant in \(v\), hence constant on \(C'\). This argument needs no path in \(C'\).

By \eqref{eq:inject} the maps into cohomology with support in \(G\) are injective in degree \(q'\) on every open subset of \(U'\). The equal images thus have the same support as the respective translated classes there. Evaluating at \(z+v+x\) gives, for \(v,v'\in C'\) and \(\|\ell(x-a)\|<1\),
\begin{equation}\label{eq:invar}
                 x\in Z\quad\Longleftrightarrow\quad x+v-v'\in Z .
\end{equation}

\paragraph{Generating all directions.}
Let \(\mathcal H\) be the additive subgroup of \(V\) generated by all the sets \(C'-C'\), for these compact connected sets in all \(Y_j\), \(j\in I\). It is dense. Indeed these difference sets are connected and contain zero. The subgroup they generate is connected, and the closure of its projection onto any finite set of coordinates is a connected closed subgroup of a Euclidean space. Such a subgroup is a real subspace. Indeed, project orthogonally off a maximal real subspace it contains. The image equals the intersection with the orthogonal complement, so it is closed. If it were nondiscrete, integer multiples of nonzero vectors tending to zero with convergent unit directions would give a whole new line in the image. The image is therefore discrete and connected, hence trivial. If a projection were not dense, some nonzero continuous linear functional would annihilate \(\mathcal H\). It would then belong to every \(E(Y_j)=E(P_j)\) for \(j\in I\), contrary to the hypothesis.

\paragraph{Staying in the cylinder.}
We justify that \eqref{eq:invar} gives a neighborhood in \(Z\), despite being local. For \(w\in\mathcal H\) with \(\|\ell(w)\|<1/3\), write \(w\) as a finite sum of permitted differences, which are closed under negation. Given \(\delta>0\), each difference can be subdivided into differences from the same \(C'\) of \(\ell\)-norm at most \(\delta\), by connectedness. In fact the equivalence classes for joining by finite chains of such steps are relatively open.

We use a weak form of the Steinitz rearrangement lemma~\cite{Steinitz}. In \(d\) real dimensions, vectors of norm at most \(\delta\) and sum \(t\) can be ordered so all partial sums have norm at most \(\|t\|+2d\delta\). For zero sum, Grinberg and Sevast'yanov~\cite{GS} give the sharper bound \(d\delta\). We include a variant of the nested-set argument in B\'ar\'any's exposition~\cite[proof of Theorem~2.1]{Barany}. First suppose the sum is zero and there are \(n\) vectors \(v_i\). For \(k=n,n-1,\ldots,1\) choose an extreme point of
\[
      0\le u_i\le1,\qquad \sum_i u_i=k,\qquad \sum_i u_i v_i=0,
\]
starting with all \(u_i=1\) at \(k=n\) and thereafter requiring the support to lie in the preceding support. Scaling by \(k/(k+1)\) gives feasibility at each step. At most \(d+1\) coordinates are fractional, since otherwise a nonzero perturbation among them preserves all the equalities. The supports \(S_k\) are nested and \(k\le |S_k|\le k+d\), using integrality of \(k\). In increasing order of \(k\), select one fresh index from \(S_k\). The first \(k\) selected indices lie in \(S_k\), so their indicator vector differs from the chosen \(u\) at stage \(k\) by at most \(2d\) in \(\ell^1\). This proves the bound for sum zero. In general append sufficiently many equal small pieces of \(-t\), reorder, and delete the appended vectors. Their total contribution to any partial sum has norm at most \(\|t\|\).

Apply this result to the projections under \(\ell\) and reorder the actual differences accordingly. For small enough \(\delta\), every projected partial sum has norm less than \(1\). Starting from \(a\), repeated application of \eqref{eq:invar} gives \(a+w\in Z\). Density of \(\mathcal H\) and relative closedness of \(Z\) now put the entire open cylinder of radius \(1/3\) about \(a\) in \(Z\). This contradicts \(q(A)=q'\ge1\), proving the lemma.
\end{proof}

\section{Proof of the closed-cover lemma}\label{sec:cover}

We first find a set where the four sign choices all have the same colors. Then we impose this condition at the two ends of a length-\(m\) list. The interior result of \sect{sec:real} will let us make the sums from the lists fall in open color sets while keeping both endpoint conditions.

Let \(F=F_1\oplus F_2\), \(U=U_1\oplus U_2\), with the notation of Lemma~\ref{lem:cover}. Put
\[
            V=\Hom_\Q(F,\R)=V_1\times V_2,\qquad
            \pi:V\longrightarrow X=\wh F
\]
where \(\pi\) reduces the values modulo one. Use the topology of pointwise convergence. Choosing rational bases identifies \(V\) with a product of at most countably many real lines. We use \(R\) on \(V\) as well as \(X\) for precomposition by \(U\), so that \(\pi R=R\pi\).

We will use two consequences of \eqref{eq:free}. For every finite-dimensional rational subspace \(E\subset F\) we have \(E\cap U^m E=0\) for all sufficiently large \(m\). Also, \(R^*:V^*\to V^*\), given by \(R^*\ell=\ell\circ R\), has no nonzero finite-dimensional invariant subspace. Indeed the \(\Q[z]\)-module generated by finitely many elements of \(F\), with \(z\) acting by \(U\), is finitely generated and torsion-free, hence free. In a module basis, degrees of the coordinates of elements of \(E\) are uniformly bounded, whereas multiplication by \(z^m\) shifts all degrees past this bound. For the second assertion \(V^*=F\otimes_\Q\R\), and any finite set of functionals belongs to the scalar extension of such a free module, which is free over \(\R[z]\). There is no nonzero vector killed by a nonzero real polynomial in \(R^*\), proving the assertion.

\subsection{Finding simultaneous sign choices}

We use a Bourgin--Yang type argument. The idea is to test the complement of a zero set by asking which cohomology classes on a base survive pullback. This is the principle behind the cohomological index of Fadell and Husseini~\cite{FH}. We carry out the calculation over a finite product of projective spaces.
The sign group \(\Delta=\{\pm1\}^2\) acts by coordinatewise sign changes on \(V\) and \(X\). Fix a compatible metric on the compact metrizable space \(X\), and discard any empty cover members. For each \(x\in X\) and each color \(c\), form the vector
\[
             \big(\dist(\eps x,E_c)\big)_{\eps\in\Delta}
\]
and subtract its mean from all four entries. Together these give a continuous equivariant map into \(r\) copies of the reduced real regular representation of \(\Delta\) (use zero coordinates for discarded colors). Write \(\Psi\) for this map and \(D\) for its zero set. At each point of \(D\), all four sign choices belong to precisely the same set of cover members.

We claim that
\begin{equation}\label{eq:qupper}
                      q(\pi^{-1}D)\le d,\qquad d=3r .
\end{equation}
Here is the cohomological argument, still with coefficients in \(\F\). If this failed, \(Y_0=V\setminus\pi^{-1}D\) would be nonempty with zero reduced cohomology in degrees \(0,\ldots,d-1\), by the exact sequence of the pair and contractibility of \(V\). In particular \(Y_0\) would be path connected. Let \(\Delta\) act on \(P=S^d\times S^d\) by the two antipodal maps. This action is free, so \(P\) is a principal \(\Delta\)-bundle over \(\mathbb{RP}^d\times\mathbb{RP}^d\). We require no freeness on \(Y_0\). The bundle
\[
       (S^d\times S^d)\times_\Delta Y_0
                 \ \longrightarrow\ \mathbb{RP}^d\times\mathbb{RP}^d
\]
induces an injection on mod-two cohomology in degree \(d\).

Denote this bundle projection by \(b\). For injectivity we use the acyclic carrier argument~\cite[\S13, Theorem~13.4]{Munkres} truncated in degree \(d\). The universal coefficient theorem over \(\F\) gives \(\widetilde H_i(Y_0)=0\) for \(i<d\). Triangulate the base and order its vertices. On simplicial chains of the base we construct a chain map \(s\) through degree \(d\) into singular chains of the total space, with \(s(\sigma)\) supported over each closed simplex \(\sigma\). Choose a point over each vertex. If \(s\) is defined in degrees below \(j\), then \(s(\partial\sigma)\) for a \(j\)-simplex is a cycle in \(b^{-1}(\sigma)\), of augmentation zero when \(j=1\). The bundle is trivial over \(\sigma\), so the cycle bounds there for \(j\le d\). Choose such a filling as \(s(\sigma)\).

The composite \(b_*s\) is chain homotopic through degree \(d\) to the usual inclusion \(\iota\) of simplicial chains into singular chains. Indeed, having defined the homotopy \(h\) on the faces, fill \(b_*s(\sigma)-\iota(\sigma)-h(\partial\sigma)\) inside the contractible simplex \(\sigma\), starting with \(h=0\) on vertices. It follows that \(b_*\) is onto in degree \(d\), since every homology class of the base has a simplicial representative. Dualizing gives the claimed injection.

Write \(W_\Delta\) for the \(3r\)-dimensional representation used above. Equivariance makes \([u,v]\mapsto([u,v],[u,\Psi(\pi v)])\) a nowhere zero section of the pullback by \(b\) of \(P\times_\Delta W_\Delta\). By the Whitney product formula~\cite[\S4]{MS}, the top Stiefel--Whitney class of the bundle on the base is
\[
                x^r y^r(x+y)^r\quad\text{in}\quad
                 \F[x,y]/(x^{d+1},y^{d+1}),
\]
where \(x,y\) are the degree-one generators. This is the two-factor case of the Dickson polynomial calculation in the hyperplane mass partition problem~\cite[proof of Theorem~4.1]{MVZ}. Indeed each reduced regular representation is the sum of the three nontrivial sign lines, whose first classes are \(x,y,x+y\). The third line is the tensor product of the first two, so its first class is their sum, as is also seen by restricting to each projective factor. The displayed class is nonzero (it contains \(x^{2r}y^r\)), whereas the pullback must vanish by the section~\cite[\S4, Prop.~4]{MS}. This contradicts injectivity and proves \eqref{eq:qupper}.

Choose a nonzero local class of minimal degree \(q=q(\pi^{-1}D)\) and let \(Z\) be its support as in \sect{sec:real}. Choose \(v_0\in Z\) minimizing the number of \(E_c\) containing \(\pi v_0\). Write \(p=\pi v_0\) and let \(J\) be this nonempty set of colors. Near \(p\) no color outside \(J\) occurs, by finiteness and closedness. It follows by minimality that on \(Z\) near \(v_0\) the set of colors is exactly \(J\). Put
\[
   D_J=\{x\in D:\eps x\in E_c\text{ for all }\eps\in\Delta,\ c\in J\}.
\]
On a small open cylinder \(W\) about \(v_0\), we have
\[
       Z\cap W\ \subset\ \pi^{-1}D_J\cap W\ \subset\ \pi^{-1}D\cap W.
\]
The class on \(W\) lifts to one supported on \(Z\cap W\), and hence factors through a class
\(\beta\in H^q(W,W\setminus\pi^{-1}D_J)\). Choose a finite relative \(q\)-cycle \(a\) for \((W,W\setminus\pi^{-1}D)\) pairing to \(1\) with the original class. Its boundary avoids \(\pi^{-1}D_J\), so naturality gives \(\langle\beta,a\rangle=1\) for the intermediate pair.

\subsection{Meeting both endpoint conditions}
Choose a finite-dimensional rational \(E\subset F\) containing all the coordinates defining \(W\) and sufficiently many characters that any point of \(X\) agreeing on \(E\) with the reduction of a point in the boundary chain of \(a\) avoids \(D_J\). This uses a finite cover of that compact boundary image by cylinders disjoint from \(D_J\). Take \(Q=2d\), and choose \(m\) with
\[
      E\cap U^m E=0,\qquad
      m>2\dim_\Q E,\qquad
      m\ge (Q+1)^2+1 .
\]
Write \(H=E+U^m E\), and let \(X_H=\{x\in X:x|_H=0\}\). For \(t\in X_H\) put
\[
       A_t=\{v\in V:t+\pi v\in D_J,\quad R^m(t+\pi v)\in D_J\}.
\]
We prove the uniform assertion
\begin{equation}\label{eq:At}
                        q(A_t)\le2q\qquad(t\in X_H).
\end{equation}

By the direct sum defining \(H\), there is a continuous real linear map \(\mathcal L:V^2\to V\) such that
\[
       \mathcal L(x,y)|_E=x|_E,\qquad
          (R^m\mathcal L(x,y))|_E=y|_E.
\]
Use the prescribed values on \(H\) and set the remaining basis values to zero. Set \(W'=\{v:v,R^m v\in W\}\). The singular cross product gives a chain
\[
                        z=\mathcal L_*(a\times a)
\]
in \(W'\) with boundary outside \(A_t\) for every \(t\in X_H\). Indeed the boundary of the cross product is carried by pairs with at least one factor in the boundary chain of \(a\), and both relevant restrictions to \(E\) are unchanged.

First let \(t=\pi w\) with \(w|_H=0\). The map
\[
                 v\longmapsto (v+w,R^m(v+w))
\]
sends \(W'\) into \(W^2\), and off \(A_t\) it sends at least one coordinate outside \(\pi^{-1}D_J\). Its composition with \(\mathcal L\) agrees on the \(E\)-coordinates of each factor with the identity on \(W^2\). On the chain \(a\times a\) the straight-line homotopy to the identity therefore stays in \(W^2\). At each point of the boundary chain, one factor retains the \(E\)-coordinates of the corresponding point of the boundary of \(a\) throughout the homotopy. This keeps the boundary prism in the complement of \((\pi^{-1}D_J)^2\), which is all that the chain argument needs. The relative cross product here is defined since the complement of \((\pi^{-1}D_J)^2\) in \(W^2\) is the union of the two open sets where one factor misses \(\pi^{-1}D_J\). By the singular prism formula on \(a\times a\) and the cross product pairing, the pullback of \(\beta\times\beta\) evaluates on \(z\) to \(\langle\beta,a\rangle^2=1\). Thus \(z\) is nonzero in \(H_{2q}(W',W'\setminus A_t)\).

These real offsets are dense in \(X_H\). Indeed on \(F/H\) any homomorphism to \(\T\) can be matched on finitely many elements by the reduction of a rational linear functional. Lift its values on a basis of the finitely generated additive subgroup spanned by those elements, and extend rational-linearly. Such a basis is rationally independent because it is integrally independent. If \(z\) were zero in relative homology at some other \(t\), one could write \(z=\partial B+C'\) with finite chains in \(W'\) and the compact image of \(C'\) disjoint from \(A_t\). The offsets \(t'\) for which \(A_{t'}\) meets that compact image form a closed set, by joint closedness of the endpoint conditions and compactness. The same bounding chain thus works for all sufficiently close offsets. This contradicts density. The field universal coefficient theorem now gives \eqref{eq:At}.

\subsection{Choosing the offsets}
Let \(O=\bigcup_c \inte_X E_c\). This is open dense since the \(E_c\) form a finite closed cover. The distinction between real and compact interiors matters. For example, in \(\Hom_\Q(\Q,\R)\) an interval of length less than \(1\) maps to at most one point in each fiber of evaluation at \(1\) on \(\wh\Q\), while those fibers have no isolated points. We use the freedom in \(t\) from \eqref{eq:At} to obtain density in the real space after suitable translations in the compact group.

The sum of the compact subgroups \(R^j X_H\), \(0\le j<m\), is all of \(X\). Its annihilator is
\(\bigcap_{j=0}^{m-1} U^{-j}H\). A nonzero element there would have its first \(m\) iterates in \(H\), which is impossible since those iterates are linearly independent by \eqref{eq:free} and \(m>\dim_\Q H\).

Choose a sequence \(t_i\in X_H\), \(i\in\N\), as follows. For any \(2m+1\) distinct indices, one called \(i_*\) and the others \(i_{g,j}\) with \(g=1,2\) and \(0\le j<m\), write
\begin{equation}\label{eq:zoffset}
     u=p+2\left(
               \sum_{j=0}^{m-1} R_1^j(t_{i_{1,j}}-t_{i_*})_1,\
               \sum_{j=0}^{m-1} R_2^j(t_{i_{2,j}}-t_{i_*})_2
             \right).
\end{equation}
We require that for every such array,
\begin{equation}\label{eq:generic}
                   \{v\in V:u+\pi v\in O\}
                   \quad\text{be open dense in }V.
\end{equation}
To prove existence, for each array the map from \(X_H^\N\) to \(u\) is a translate of a continuous surjective homomorphism onto \(X\). In fact fix \(t_{i_*}=0\), use \(\sum_{j<m}R^j X_H=X\) separately in each group of indices, and note that multiplication by 2 is an automorphism of \(X\). The map is therefore open. For each array and each \(v\) in a fixed countable dense subset of \(V\), the condition \(u+\pi v\in O\) is open dense in \(X_H^\N\). Baire's theorem for this compact metrizable space proves \eqref{eq:generic} simultaneously.

\subsection{Choosing the real parameters}
For every \(i\), use \eqref{eq:At} and Lemma~\ref{lem:directions} to choose a patch \(P_i\subset A_{t_i}\) from a class of minimal degree at most \(Q\), with \(E(P_i)\) unchanged on further relatively open subpatches. To distinguish these spaces from the closed colors write \(L_i=E(P_i)\subset V^*\). In particular \(\dim L_i\le Q\).

We can pass to an infinite subsequence such that
\begin{equation}\label{eq:raminter}
            \bigcap_{j=0}^{Q}(R^*)^{-j} L_{i_j}=0
                   \qquad(i_0<\cdots<i_Q).
\end{equation}
Indeed apply the infinite Ramsey theorem~\cite{Ramsey} successively for each length \(1\le l\le Q+1\), coloring increasing tuples by the dimension of
\[
          \mathcal F(i_0,\ldots,i_{l-1})
                    =\bigcap_{j=0}^{l-1}(R^*)^{-j} L_{i_j}.
\]
On the resulting subsequence let \(d_l\) be the dimension for length \(l\). These dimensions are nonincreasing, with \(d_1\le Q\). If \(d_{Q+1}>0\), two consecutive dimensions satisfy \(d_l=d_{l+1}>0\). Inclusions and equality of dimensions then give
\[
       \mathcal F(i_0,\ldots,i_{l-1})=(R^*)^{-1}\mathcal F(i_1,\ldots,i_l)
\]
for all increasing \((l+1)\)-tuples. Appending the same \(l\) later indices to any two \(l\)-tuples and applying this identity \(l\) times shows the space is constant on \(l\)-tuples. We obtain a nonzero finite-dimensional invariant subspace of \(R^*\), which was excluded at the start of this section. This proves \eqref{eq:raminter}.

Pick \(v_i^0\in P_i\). Pass to a further subsequence along which \(t_i+\pi v_i^0\) converges in \(X\). Choose one late index \(i_*\) and put \(h_*=t_{i_*}+\pi v_{i_*}^0\). Discard the preceding indices and reserve \(i_*\) solely for this point. For each other remaining index we will use
\[
                            h_i=t_i+\pi v_i,\qquad v_i\in P_i .
\]
All of \(h_*,h_i,R^m h_*,R^m h_i\) are in \(D_J\). Choose \(i_*\) sufficiently late and shrink the remaining patches around \(v_i^0\) so that for any two increasing \(m\)-tuples of distinct indices, disjoint from one another, the point
\begin{equation}\label{eq:vertices}
                 p+2\left(\sum_{j=0}^{m-1} R_1^j(h_{i_{1,j}}-h_*)_1,\
                           \sum_{j=0}^{m-1} R_2^j(h_{i_{2,j}}-h_*)_2\right)
\end{equation}
avoids every \(E_c\) with \(c\notin J\). Indeed the expression equals \(p\) when all \(2m+1\) inputs equal the limit in \(X\). By continuity a single neighborhood of that limit works for all \(2m+1\) inputs. We take the tail inside this neighborhood and restrict each patch to keep its image there. The spaces \(L_i\) are unchanged.

Divide the remaining indices into two disjoint infinite sets \(I_1,I_2\). We claim that the \(v_i\) can be chosen so that \emph{every} point \eqref{eq:vertices} with the \(g\)-th tuple from \(I_g\) belongs to \(O\). The product of the patches is a Baire space, since each is locally closed in a completely metrizable space and the product is countable. For each fixed choice of tuples, membership in \(O\) is an open condition on the parameters. To see density, impose arbitrary nonempty relatively open restrictions on finitely many of the patches.

In group \(g\), the sums of real vectors
\[
                            \sum_{j=0}^{m-1} R^j v_{i_{g,j}}
\]
have closure with nonempty interior in \(V\) by Lemma~\ref{lem:sums}. Indeed the space of functionals for the \(j\)-th shifted patch is \((R^*)^{-j}L_{i_{g,j}}\), and \eqref{eq:raminter} gives the required zero intersection on every consecutive block after factoring out the common power. The linear homeomorphisms \(R^j\) preserve the local cohomology conditions. Projecting the sums onto \(V_g\) still gives closure with nonempty interior, as the coordinate projection is open. The two groups use independent parameters. Hence the real part of \eqref{eq:vertices}, meaning the vector added via \(\pi\) to \(u\) of \eqref{eq:zoffset}, ranges over a set whose closure contains a nonempty open subset of \(V\). The fixed contributions from \(v_{i_*}^0\) and the scalar factor 2 do not change this conclusion. This set of real vectors meets the open dense set \eqref{eq:generic}, proving density of the condition. Baire's theorem now gives the claim for all tuples at once.

\subsection{The final Ramsey choice}
Color each pair of \(m\)-subsets of \(I_1,I_2\), listed in increasing order, by a \(c\) for which \eqref{eq:vertices} is in \(\inte_X E_c\). All such colors lie in \(J\). There are subsets of size \(m+1\) in each group such that all pairs of \(m\)-subsets chosen from them have the same color. To see this, take a finite subset of \(I_1\) of size at least the ordinary \(r\)-color Ramsey number for \(m\)-subsets and target size \(m+1\). Color \(m\)-subsets in \(I_2\) by the finite vector of colors for all those first-group choices, and find \(m+1\) indices homogeneous for this vector. Apply the finite Ramsey theorem~\cite{Ramsey} to the first group.

Relabel the selected points in increasing order as \(h_{g,0},\ldots,h_{g,m}\). Taking in each group the first or the last \(m\) points gives precisely the four interior memberships in \eqref{eq:window}. The chosen color belongs to \(J\), so the sign conditions hold by the definition of \(D_J\) and the choice of \(p\).

This completes the proof of Lemma~\ref{lem:cover}.

\newpage
\section[Counting solutions]{Counting solutions and the number of variables}\label{sec:countend}

We now remove solutions with repeated entries from the count introduced in \sect{sec:reduce}.

\begin{cor}\label{cor:many}
For each \(r\ge1\) there is a \(\delta_r>0\) such that, for every sufficiently large \(k\), every \(r\)-coloring of \([N_k]\) gives at least
\[
                \delta_r\,\frac{N_k^{23}}{\|a^{(k)}\|_\infty}
\]
ordered monochromatic solutions with pairwise distinct entries. The total number of solutions, with no color or distinctness restrictions, is \(O(N_k^{23}/\|a^{(k)}\|_\infty)\).
\end{cor}

\begin{proof}
Write \(N=N_k\). The two lemmas and \sect{sec:reduce} exclude \eqref{eq:small} on any subsequence. Hence for some \(\varepsilon_r>0\), all sufficiently large \(k\) and every \(r\)-coloring \(\chi\), we have \(Z_k(\chi)\ge\varepsilon_r N^{23}/M\).

For each pair of positions, identify their variables and solve for any one of the other variables. This leaves at most \(N^{22}\) choices. Consequently the number of monochromatic solutions with a repeated entry, multiplied by \(M/N^{23}\), is at most \(\binom{24}{2}M/N=o(1)\). For large \(k\) the distinct solutions thus retain at least half the lower bound.

For the upper bound, fix the last 22 entries. The possible first two form a subset of an affine lattice with step \((a_2,-a_1)\), by coprimality. There are \(O(1+N/M)\) such pairs in the box. Both bounds now follow from \(\|a^{(k)}\|_\infty\asymp M\).
\end{proof}

This proves Theorem~\ref{thm:main}. A natural remaining question is the least number \(n_0\) of variables for which the finite degrees of regularity are unbounded. By Fox and Kleitman~\cite[Theorem~2]{FK} and Theorem~\ref{thm:main},
\[
                         4\le n_0\le24 .
\]
For the usual definition allowing repeated entries, unboundedness persists in every larger dimension. Replace any one coefficient \(b\) by \(H,b-H\), with \(H\) larger than twice the sum of the absolute values of the coefficients. A subsum using exactly one of the new entries cannot vanish by size. A nonempty subsum using both or neither is a nonempty subsum of the original list. Every old solution lifts by giving the two new variables the same value.

\begingroup
\small
\setlength{\emergencystretch}{2em}
\phantomsection

\endgroup
\end{document}